\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=156mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,65,82}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Cyclic unitary bases for subfactors of integer index},
pdfauthor={Keshab Chandra Bakshi},
pdfsubject={Depth two, weakly group-theoretical even parts and index five}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[1]
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Cat}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\W}{\mathcal W}
\newcommand{\Y}{\mathcal Y}
\newcommand{\id}{\mathbf 1}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\mat}[1]{M_{#1}(\C)}
\newcommand{\op}{\operatorname}
\newcommand{\End}{\op{End}}
\newcommand{\Hom}{\op{Hom}}
\newcommand{\FP}{\op{FPdim}}
\newcommand{\Tr}{\op{Tr}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title[Cyclic unitary bases for subfactors]{Cyclic unitary bases for subfactors\\ of integer index}
\author{Keshab Chandra Bakshi}
\address[K. C. Bakshi]{Department of Mathematics,
  Indian Institute of Technology Kanpur, Kanpur 208016, India}
\email{keshab@iitk.ac.in, bakshi209@gmail.com}
\date{31/12/2026}
\subjclass[2020]{46L37, 18M20}
\keywords{Subfactor, Pimsner--Popa basis, depth two, Jones index, fusion category}
\begin{document}
\lefthyphenmin=3
\righthyphenmin=3
\hyphenpenalty=250

\begin{abstract}
Motivated by Popa's question on unitary orthonormal bases,
we seek Pimsner--Popa bases consisting of the powers of one unitary
whose order equals the index. At depth at most two we prove
that integrality of the Jones index is necessary and sufficient,
with no restriction on the first relative commutant. At finite
depth we prove sufficiency when the even part is weakly
group-theoretical. In both cases we also construct a basis
of self-adjoint unitaries containing the identity. More generally,
every finite-dimensional $C^*$-algebra of dimension equal to the
index embeds in the larger factor orthogonally to the smaller
one, with its canonical trace. Applications
include regular subfactors and finite-depth Bisch--Haagerup
inclusions. A finite-depth counterexample of integer index
would therefore give an integral unitary fusion category that is
not weakly group-theoretical, answering a question of Etingof,
Nikshych and Ostrik. We deduce the existence of cyclic bases for
every finite-depth subfactor of index five. At the same index we
construct both kinds of bases explicitly for a family of infinite-depth
commuting-square subfactors.
\end{abstract}
\maketitle

\section{Introduction}

Let $N\subset M$ be an inclusion of $\II$ factors with finite
Jones index $d=[M:N]$. We write $\tau$ for the normalized trace
and $E_N$ for the trace-preserving conditional expectation.
A \emph{unitary orthonormal basis} for $M$ over $N$ is a family
$u_0,\ldots,u_{b-1}$ of unitaries in $M$ such that
\begin{equation}\label{basis}
 E_N(u_s^*u_t)=\delta_{st}\id,\qquad
 x=\sum_{t=0}^{b-1}u_t E_N(u_t^*x)\quad(x\in M).
\end{equation}
The second identity is the Pimsner--Popa reconstruction formula
\cite{PP}. When $d$ is an integer, the right $N$-module $L^2(M)$
is free of rank $d$. The issue is whether its orthonormal
generators can all be chosen to be unitaries in the ambient
factor. In his study of orthogonal subalgebras, Popa asked the
following question.

\begin{question}[Popa {\cite[\S3.5]{Po}}]\label{popa}
If $N'\cap M=\C\id$ and $[M:N]=d$ is an integer with $d\ge5$,
does $M$ have an orthonormal basis of $d$ unitaries over $N$?
\end{question}

There is a natural reason to replace irreducibility by
extremality. For a projection $p\in N'\cap M$ there are two
ways to measure the size of $pL^2(M)$. Its normalized right
$M$-dimension is $\tau(p)$, whereas its normalized left
$N$-dimension is $d^{-1}\dim({}_N pL^2(M))$. The inclusion
is \emph{extremal} when these numbers agree for every such $p$.
Irreducibility implies extremality. As we show in
Proposition~\ref{necessary}, a unitary orthonormal basis forces
both extremality and integrality of the index. The following
modification of Popa's question asks whether these necessary
conditions suffice.

\begin{question}[Bakshi--Bhat {\cite[Question~8.1]{BB}}]\label{extremal}
Does every extremal subfactor of finite integer index admit a
unitary orthonormal Pimsner--Popa basis?
\end{question}

We shall ask for a particularly simple multiplication law.
Call a unitary orthonormal basis \emph{cyclic} if it has the form
\[
                     1,u,\ldots,u^{d-1},\qquad u^d=1 .
\]
In a crossed product $M=N\rtimes C_d$ by an outer action,
the unitary implementing a generator of $C_d$ gives such a basis,
since $E_N$ selects the coefficient of the identity. In general
we do not require $u$ to normalize $N$.

\begin{question}[Cyclic basis problem]\label{qcyclic}
For every extremal inclusion $N\subset M$ of integer index $d$,
can one find a unitary $u\in M$ with $u^d=1$ and
$E_N(u^k)=0$ for $1\le k<d$?
\end{question}

Three features of this formulation are useful. First, the adjoint
permutes the powers of $u$, so one family gives orthonormal
expansions on both sides. Second, the spectral projections of $u$
are precisely a partition of unity $p_0,\ldots,p_{d-1}$ with
\begin{equation}\label{uniform}
                         E_N(p_j)=d^{-1}\id
                         \quad(0\le j<d).
\end{equation}
Thus one seeks a copy of $\C^d$ in $M$ with uniform trace and
orthogonal to $N$ in the sense that $E_N(x)=\tau(x)\id$ on this
copy. In Popa's terminology \cite[\S3.4]{Po} we seek the uniform
tuple of relative dimensions. The distinction between a single
projection and a partition matters here. C\'aceres determines the
scalar relative dimension set for extremal inclusions and points
out that one still has to arrange simultaneous orthogonality
\cite[Remarks~6.4--6.5]{Ca}.

Third, cyclicity has a direct explanation in the basic construction.
A unitary orthonormal basis for $N\subset M$ gives a partition
as in \eqref{uniform} for $M\subset M_1$ by conjugating the
Jones projection. Conversely, every such partition in $M_1$ gives
a unitary orthonormal basis for $N\subset M$. Consequently
Questions~\ref{extremal} and~\ref{qcyclic} are equivalent as
universal assertions. The change of inclusion in this statement
is important. In the cases treated here we obtain cyclicity for
the original inclusion by a construction inside $M$.

\subsection*{Results}
For regular subfactors of finite index, Bakshi and Gupta
\cite{BGu} proved existence of a unitary orthonormal basis when
the first relative commutant is simple or abelian. They conjectured
that every finite-index regular subfactor admits such a basis.
Crann, Kribs and Pereira \cite{CKP} proved the Bakshi--Gupta
conjecture. For further work on unitary orthonormal Pimsner--Popa
bases for regular inclusions, see also the forthcoming preprint of
Bakshi, Bhat, Gupta and Guruprasad \cite{BBGG}.

At depth two, Bakshi and Guin \cite[Theorem~1.3]{BG} treated the
case of a simple first relative commutant. Bakshi and Bhat
\cite[Theorem~8.5]{BB} treated an abelian first relative commutant
under a superextremality hypothesis. Our first result allows an
arbitrary first relative commutant.

\begin{main}\label{A}
Let $N\subset M$ have finite index and depth at most two.
A unitary orthonormal basis exists if and only if $[M:N]$ is an
integer. Whenever it exists, one can choose a cyclic basis.
\end{main}

The proof starts from the finite-dimensional inclusion problem of
\cite{BB}. In the subfactor setting one can amplify the two
finite-dimensional algebras by the same matrix algebra and then
realize the amplified inclusion inside $N\subset M$. This
freedom allows us to use two Fourier transforms of different
orders. One enforces unitarity in each matrix block and the other
enforces orthogonality for the conditional expectation.

At greater depth we use the even part, the tensor category
generated by the $N$-$N$ bimodule $L^2(M)$. A fusion category is
\emph{nilpotent} if it is obtained from finite-dimensional complex
vector spaces by a finite sequence of faithful gradings by finite
groups, with each preceding category the neutral component of the
next. It is \emph{weakly group-theoretical} if it is categorically
Morita equivalent to a nilpotent fusion category \cite{ENO,GN}.

\begin{main}\label{B}
Suppose that $N\subset M$ has finite depth and integer index.
If its even part is weakly group-theoretical, then $M$ has a
cyclic unitary orthonormal basis over $N$.
\end{main}

In both theorems one can also choose a basis of self-adjoint
unitaries containing the identity (Corollary~\ref{strength}).
The two choices of basis serve different purposes. Cyclicity
specifies the multiplication law, while self-adjointness gives
the same coefficients up to adjoint in left and right
reconstruction. Proposition~\ref{latin} relates the two choices
to the addition and subtraction tables of a cyclic group.

A cyclic basis spans a copy of $\C^d$ orthogonal to $N$. One
can prescribe the entire algebra in this observation. Under the
same hypotheses, for any $d$-dimensional $C^*$-algebra $A$ with
canonical trace $\tau_A$, there is a unital embedding $\pi:A\to M$
such that
\[
 E_N(\pi(a))=\tau_A(a)\id\quad(a\in A),\qquad
 M=\operatorname{span}\pi(A)N .
\]
In particular, any group of order $d$ can occur as the
multiplication table of a basis (Theorem~\ref{complement} and
Corollary~\ref{groups}). No normalization of $N$ by the basis
elements is asserted.

A fusion category is \emph{integral} if the Frobenius--Perron
dimensions of all its simple objects are integers. It is
\emph{weakly integral} if the sum of their squares is an integer.
Etingof, Nikshych and Ostrik ask whether a weakly integral fusion
category can fail to be weakly group-theoretical
\cite[\S11, Question~2]{ENO}. Both even parts of a finite-depth
subfactor of integer index are integral
(Lemma~\ref{integral}). Hence a negative answer to their question
would give a positive answer to all three basis questions at
finite depth. We prove the precise implication in
Corollary~\ref{eno}.

\begin{main}\label{C}
Every finite-depth subfactor of index five admits a cyclic
unitary orthonormal basis and a self-adjoint unitary orthonormal
basis containing the identity. Both conclusions hold for the horizontal
limit inclusions of the four-star commuting squares
$S(2,2,2,2)$ in Proposition~\ref{star}, including the examples
with principal graph $A_\infty$.
\end{main}

For the finite-depth assertion, irreducibility follows from the
square-free index. The classification of Izumi, Morrison, Penneys,
Peters and Snyder \cite{IMPPS} then reduces the problem to
group--subgroup standard invariants and their duals. In the
infinite-depth examples the five projections can be written down
in the first commuting square. That construction uses the
particular realization. The existence of such a basis for an
arbitrary Temperley--Lieb--Jones inclusion of index five remains
unresolved here.

Section~\ref{tower} explains cyclicity and the passage to the
basic construction. Section~\ref{reduction} gives the
finite-dimensional reduction common to the proofs of
Theorems~\ref{A} and~\ref{B}. The two constructions occupy
Sections~\ref{depth} and~\ref{category}. Section~\ref{applications} treats orthogonal subalgebras and gives numerical
criteria and examples, including irreducible inclusions of
index six and unbounded depth. We return to index five
in Section~\ref{five}.

\section{Cyclic bases and the basic construction}\label{tower}

We use normalized traces on the Jones tower
$N\subset M\subset M_1\subset M_2$ and write $e=e_N\in M_1$,
$f=e_M\in M_2$ for the Jones projections. In particular
\cite{J,PP},
\begin{equation}\label{jones}
            exe=E_N(x)e,\qquad E_M(xey)=d^{-1}xy
            \qquad(x,y\in M).
\end{equation}
Since $MeM$ linearly spans a weakly dense subspace of $M_1$,
the first identity gives $eM_1e=Ne$. The second
shows that $x\mapsto xe$ is injective on $M$. We use
$[m]=\{0,\ldots,m-1\}$ and $\zeta_m=\exp(2\pi\mathrm i/m)$.

\begin{proposition}\label{necessary}
If $M$ admits a unitary orthonormal basis over $N$, then $d$
is its cardinality and $N\subset M$ is extremal. Conversely,
at integer index $d$, any $d$ orthonormal unitaries form a basis.
\end{proposition}
\begin{proof}
For an orthonormal family $(u_j)$, the projections $q_j=u_j e u_j^*$
are mutually orthogonal by \eqref{jones}. On $L^2(M)$ they act by
\[
               q_j\widehat x=\widehat{u_j E_N(u_j^*x)} .
\]
Thus reconstruction means exactly that $\sum_j q_j=1$. Since
each $q_j$ has trace $1/d$, a basis has $d$ terms. Conversely,
$d$ such projections exhaust the identity by faithfulness of
the trace.

Now let $(u_j)$ be a basis and let $p\in N'\cap M$ be a projection.
Right multiplication $R_p$ by $p$ on $L^2(M)$ is right $N$-linear,
so $R_p\in M_1=\End_{-N}(L^2(M))$. The basis implements a right
module unitary
\[
           L^2(N)^d\longrightarrow L^2(M),\qquad
                 (\xi_j)_j\longmapsto\sum_j u_j\xi_j .
\]
In these coordinates $R_p$ has matrix
$(E_N(u_i^*u_jp))_{i,j}$. Indeed right multiplication by $p$
commutes with the right coefficients in $N$. Each diagonal
entry is $E_N(p)$, by unitarity of $u_i$. Thus the unnormalized
right $N$-dimension of $L^2(M)p$ is $d\tau(p)$. The antiunitary
$\widehat x\mapsto\widehat{x^*}$ carries this space onto
$pL^2(M)$ and interchanges right and left actions. This gives
$\dim({}_N pL^2(M))=d\tau(p)$, as required.
\end{proof}

\begin{lemma}\label{cyclic}
For integer $d$, the following are equivalent.
\begin{enumerate}
\item $M$ has a cyclic unitary orthonormal basis over $N$.
\item There is a unitary $u\in M$ satisfying
\begin{equation}\label{moments}
                 u^d=1,\qquad E_N(u^s)=0\quad(1\le s<d).
\end{equation}
\item There are $d$ pairwise orthogonal projections in $M$
summing to one and satisfying \eqref{uniform}.
\end{enumerate}
In this case every $x\in M$ has the two expansions
\[
  x=\sum_{j\in[d]}u^j E_N(u^{-j}x)
   =\sum_{j\in[d]} E_N(xu^{-j})u^j .
\]
\end{lemma}
\begin{proof}
A cyclic basis satisfies \eqref{moments} by orthogonality to $1$.
Conversely, reducing $t-s$ modulo $d$ shows that
$E_N((u^s)^*u^t)=\delta_{st}\id$ for $s,t\in[d]$.
Proposition~\ref{necessary} gives the first expansion. Apply it
to $x^*$, take adjoints and replace $j$ by $-j$ modulo $d$ to
obtain the second.

If $u^d=1$, the spectral projection of $u$ at $\zeta_d^j$ is
\[
                 p_j=\frac1d\sum_{s\in[d]}\zeta_d^{-js}u^s .
\]
Indeed the polynomial on the right takes the value
$\delta_{jk}$ at $\zeta_d^k$. Under \eqref{moments} its
expectation is $d^{-1}\id$. In the other direction, given the
partition, put $u=\sum_j\zeta_d^j p_j$. Orthogonality gives
$u^s=\sum_j\zeta_d^{sj}p_j$, so $u^d=1$ and the sum of the
$d$ characters gives \eqref{moments}.
\end{proof}

The next statement is the uniform case of the correspondence
between orthonormal systems and tuples of relative dimensions in
\cite[\S\S3.4--3.5]{Po}. We include the argument to keep track of
the inclusion in which the cyclic generator lies.

\begin{proposition}\label{shift}
Let $d$ be an integer. There is a unitary orthonormal basis for
$M$ over $N$ if and only if there is a cyclic unitary orthonormal
basis for $M_1$ over $M$.
\end{proposition}
\begin{proof}
Given a basis $(u_j)$, Proposition~\ref{necessary} and
\eqref{jones} give a partition $q_j=u_j e u_j^*$ in $M_1$ with
$E_M(q_j)=d^{-1}\id$. Since $[M_1:M]=d$, Lemma~\ref{cyclic}
applies to $M\subset M_1$.

Conversely, take the spectral partition $(q_j)$ of a cyclic
generator in $M_1$. We show first that any projection $q\in M_1$
with $E_M(q)=d^{-1}\id$ has the form $u e u^*$ for a unitary
$u\in M$. Since $\tau(q)=\tau(e)$, choose $v\in M_1$ with
$v^*v=e$ and $vv^*=q$. The pull-down identity is
\[
                         ze=dE_M(ze)e\qquad(z\in M_1).
\]
For $z=xey$ this follows by replacing $eye$ by $E_N(y)e$.
It also holds on $M$, hence on $M_1$ by normality and ultraweak
density. It follows that $v=ve=ue$ with $u=dE_M(v)\in M$.
Consequently $q=ueu^*$ and $uu^*=dE_M(q)=1$. Finiteness
of $M$ makes $u$ unitary.

Write $q_j=u_j e u_j^*$ in this way. For $i\ne j$,
$0=u_i^*q_iq_j u_j=E_N(u_i^*u_j)e$. The injectivity in
\eqref{jones} gives orthogonality. The partition gives
reconstruction.
\end{proof}

\begin{corollary}\label{universal}
Fix a positive integer $d$. Existence of a unitary orthonormal
basis for every extremal inclusion of index $d$ is equivalent to
existence of a cyclic one for every such inclusion. The same
equivalence holds within the class of irreducible inclusions.
\end{corollary}
\begin{proof}
Only the implication towards cyclicity needs proof. Fix
$N\subset M$ in the specified class. We will exhibit it as
the basic construction of another inclusion in that class.

Choose $p\in M$ with $\tau(p)=1/d$. The inclusion
$pMp\subset pM_1p$ has index $d$ and basic construction $pM_2p$.
For this corner assertion choose matrix units of order $d$ in
$M$ with first diagonal projection $p$. They identify
$M\subset M_1$ with the common matrix amplification of the
corner inclusion. The trace-preserving expectation acts entry by
entry, and so does the Jones projection on the corresponding
$L^2$-spaces. Extremality is preserved by the basic construction
and compression \cite[Lemma~6.1]{Ca}. For irreducibility use
$M'\cap M_1=J_M(N'\cap M)J_M$, where $J_M\widehat x=\widehat{x^*}$,
and the same matrix units to identify the relative commutants
before and after compression.

By hypothesis, $pMp\subset pM_1p$ has a unitary
orthonormal basis. Proposition~\ref{shift} gives a cyclic one
for $pM_1p\subset pM_2p$. As $p$ and $e$ have the same trace in
$M_1$, conjugation by a unitary in $M_1$ carries this inclusion
onto $eM_1e\subset eM_2e$. Finally
\[
                 M\longrightarrow eM_2e,\qquad
                 x\longmapsto d\,e x f e
\]
is a unital $*$-isomorphism taking $N$ onto $Ne=eM_1e$. Indeed
$f$ commutes with $M$ and $fef=d^{-1}f$, $efe=d^{-1}e$,
which give multiplicativity and unitality. The map is faithful
since $M$ is a factor. Its range contains $eM_1 f M_1e$ by
$M_1e=Me$ and $eM_1=eM$, so normality and weak density give
surjectivity. Transporting the cyclic basis proves the assertion.
\end{proof}

For the individual inclusions in this paper a different device
will produce a cyclic generator without changing the inclusion.

\begin{lemma}\label{matrixtrick}
Suppose $U_t$, $t\in[d]$, are orthonormal unitaries over $N$ and
commute with a common unital copy of $\mat d$ in $N$. Then $M$
has a cyclic unitary orthonormal basis over $N$.
\end{lemma}
\begin{proof}
Let $(e_{st})$ be matrix units for this copy, indexed modulo $d$.
The diagonal and shift operators
\[
       D_0=\sum_t e_{tt}U_t,\qquad S=\sum_t e_{t+1,t}
\]
are unitary by the commutation hypothesis. Put $u=D_0^*S D_0$.
Then $u^d=1$ and $u^s=D_0^* S^s D_0$. Multiplying out and using
$N$-bimodularity gives
\[
 E_N(u^s)=\sum_t e_{t+s,t} E_N(U_{t+s}^*U_t)=0
 \qquad(0<s<d).
\]
The result follows from Lemma~\ref{cyclic}.
\end{proof}

\subsection*{Latin squares and self-adjoint bases}
The shift in Lemma~\ref{matrixtrick} is one of several possible
choices. The precise combinatorial condition is useful when one
asks for a basis of symmetries, that is, self-adjoint unitaries.

There is a useful parallel with unitary error bases in the sense
of Knill \cite{Knill}. In Werner's shift-and-multiply construction
\cite{Werner}, a Latin square specifies the permutation parts of
the matrices and complex Hadamard matrices supply the phases.
Proposition~\ref{latin} is a subfactor analogue of the Latin-square
part of that construction (this has been first noticed in \cite{BBGG}). Here orthogonality is measured by $E_N$.
Conjugation by a single operator-valued diagonal unitary makes
the expectation detect exactly the coincidences of two permutations.

\begin{proposition}\label{latin}
In the notation of Lemma~\ref{matrixtrick}, let $\sigma_s$,
$s\in[d]$, be permutations of $[d]$. Put
\[
 P_s=\sum_{t\in[d]}e_{\sigma_s(t),t},\qquad v_s=D_0^*P_sD_0 .
\]
Then $(v_s)$ is a unitary orthonormal basis if and only if
$(\sigma_s(t))_{s,t}$ is a Latin square, meaning that each symbol
occurs once in each row and each column. In particular the choice
$\sigma_s(t)=s-t\bmod d$ gives a basis of symmetries.
\end{proposition}
\begin{proof}
For any permutation $\pi$ the calculation in Lemma~\ref{matrixtrick}
gives
\[
 E_N\left(D_0^*\Big(\sum_t e_{\pi(t),t}\Big)D_0\right)
 =\sum_{\pi(t)=t}e_{tt}.
\]
For $v_s^*v_r$ the permutation is $\sigma_s^{-1}\sigma_r$.
Thus orthogonality for $s\ne r$ means that distinct rows
disagree in every column. Since the rows are permutations, this
is precisely the Latin square condition. Completeness follows
from Proposition~\ref{necessary}. Each map $t\mapsto s-t$ is
an involution, so its permutation matrix is self-adjoint.
\end{proof}

The addition table gives powers of one unitary and the subtraction
table gives symmetries. To obtain symmetries while retaining the
identity as a basis element we use a second matrix algebra.

\begin{lemma}\label{sym}
Suppose $u$ satisfies \eqref{moments} and commutes with a unital
system of matrix units $(f_{ij})_{i,j=1}^2$ in $N$. Then
\[
 s_0=1,\qquad s_k=f_{12}u^k+f_{21}u^{-k}\quad(1\le k<d)
\]
form a self-adjoint unitary orthonormal basis. In particular
\[
 x=\sum_{k\in[d]}s_k E_N(s_kx)
   =\sum_{k\in[d]}E_N(xs_k)s_k\qquad(x\in M).
\]
\end{lemma}
\begin{proof}
For $k,l>0$ we have $s_k^*=s_k$ and
$s_ks_l=f_{11}u^{k-l}+f_{22}u^{l-k}$. Taking $k=l$ gives
$s_k^2=1$. For $k\ne l$ the expectation vanishes by
\eqref{moments}, as does $E_N(s_k)$ for $k>0$.
Proposition~\ref{necessary} gives the right expansion.
Applying it to $x^*$ and taking adjoints gives the left one.
\end{proof}

Thus the left and right coefficient maps are related by taking
adjoints with no reindexing. In the basic construction the
projections $s_ke_Ns_k$ are mutually orthogonal and sum to one.
Each is exchanged with $e_N$ by conjugation with the same
symmetry $s_k$.

\begin{example}\label{exmatrix}
Let $N=P\otimes1\subset M=P\otimes\mat r$ with $P$ a $\II$
factor and $r>1$. The index is $r^2$ and the expectation is
normalized partial trace. The usual shift and diagonal matrices
in $\mat r$ give $r^2$ orthonormal unitaries by taking products
of their powers. Yet a cyclic generator cannot lie in
$N'\cap M=1\otimes\mat r$, since this algebra has at most $r$
nonzero mutually orthogonal projections.

To see explicitly how the extra matrix space helps, take a
unital copy of $\mat r$ in $P$. In $\C^r\otimes\C^r$ put
\[
 \xi_{a,b}=r^{-1/2}\sum_{j\in[r]}\zeta_r^{bj}\,
                     e_j\otimes e_{j+a}\qquad(a,b\in[r]),
\]
where $(e_j)$ is the standard basis and subscripts are taken
modulo $r$. Distinct $a$ give disjoint supports, and orthogonality
for fixed $a$ is the Fourier identity. The rank-one projections
onto these vectors therefore sum to one. In the normalized
partial trace of each projection only the terms with equal
indices survive, giving $r^{-2}\sum_j e_{jj}=r^{-2}\id$.
Lemma~\ref{cyclic} gives a cyclic generator in
$\mat r\otimes\mat r\subset M$.
\end{example}

\section{From matrices to a subfactor}\label{reduction}

The constructions below take place in finite-dimensional algebras.
We explain why a solution after a common matrix amplification
is enough. The point is that the amplification can be absorbed
into the choice of a subfactor of $N$.

\subsection*{The finite-dimensional inclusion}
Let $G=(g_{ij})$ be a finite nonnegative integer matrix, regarded
as a bipartite graph with $g_{ij}$ edges from $i$ to $j$. Suppose
that $a,b$ are positive integral column vectors satisfying
\begin{equation}\label{spec}
                  G^ta=b,\qquad Gb=da .
\end{equation}
We take $d\in\N$. For $c\in\N$ consider the inclusion
\begin{equation}\label{model}
 A_c=\bigoplus_i\mat{ca_i}\ \subset\ B_c=\bigoplus_j\mat{cb_j},
 \qquad
 E_c(y)_i=\sum_{e:i\to j}\frac{b_j}{d a_i}(y_j)_{e,e}.
\end{equation}
In block $j$ we identify $\C^{cb_j}$ with the direct sum of
$\C^{ca_i}$ over incoming edges $e:i\to j$. The embedding
repeats $x_i$ on each of these summands, and $(y_j)_{e,e}$
denotes the corresponding diagonal compression. The sum defining
$E_c(y)_i$ runs over all target vertices and all edges leaving $i$.
The second relation in \eqref{spec} says that its weights sum
to one.

Here is the trace calculation behind \eqref{model}. Write
$\Tr$ for ordinary, unnormalized matrix trace. Give each minimal
projection of block $i$ in $A_c$ weight $a_i/(c\|a\|_2^2)$ and
each minimal projection of block $j$ in $B_c$ weight
$b_j/(cd\|a\|_2^2)$. These are tracial states since
\[
         \|b\|_2^2=\langle G^ta,b\rangle
                     =\langle a,Gb\rangle=d\|a\|_2^2 .
\]
They agree on $A_c$ by $Gb=da$. Pairing $y$ against a matrix
$x_i$ supported in block $i$ gives
\[
 \sum_{e:i\to j}\frac{b_j}{cd\|a\|_2^2}
    \Tr\big(x_i(y_j)_{e,e}\big)
   =\frac{a_i}{c\|a\|_2^2}\Tr\big(x_i E_c(y)_i\big).
\]
Thus $E_c$ is the trace-preserving conditional expectation.

We say that the data $(G,a,b)$ \emph{admit a basis after
amplification} if for some $c$ there are $d$ unitaries $U_s$
in $B_c$ with $E_c(U_s^*U_t)=\delta_{st}\id$. This is the
amplified form of the problem in \cite{BB}. Indeed
$\dim B_c=d\dim A_c$, and the mutually orthogonal right modules
$U_s A_c$ all have dimension $\dim A_c$. Hence they span $B_c$,
and the coefficients of any $y\in B_c$ are $E_c(U_s^*y)$.

We shall use two elementary consequences. Tensoring the $U_s$
with an identity gives a basis at every multiple of $c$.
In particular, at amplification $dc$, the unitaries
$1_d\otimes U_s$ commute with $\mat d\otimes1$. The calculation
in Lemma~\ref{matrixtrick} gives a unitary satisfying
\eqref{moments} for $E_{dc}$. The Fourier formula of
Lemma~\ref{cyclic} therefore gives a partition of unity into
$d$ projections of expectation $d^{-1}\id$. These two
calculations work for matrix algebras with centre as well.

\subsection*{Bimodules and dimensions}
Put $X={}_N L^2(M)_M$. We use juxtaposition for relative tensor
product over the common factor and a bar for conjugation.
For a bifinite bimodule $K$ denote its right von Neumann
dimension by $\rho(K)$ and its left dimension by
$\ell(K)=\rho(\overline K)$. Thus $\rho(X)=1$ and $\ell(X)=d$.
A simple bimodule has only scalar bimodule endomorphisms.

We recall why both dimensions are multiplicative. If
$K_R=pL^2(R)^r$ and $H$ is an $R$-$S$ bimodule, then
$(KH)_S=pH^r$. The dimension trace on $\End_{-S}(H^r)$ has
value $r\rho(H)$ at the identity. Its restriction to the
factor $M_r(R)$ must therefore be $\rho(H)(\Tr_r\otimes\tau_R)$.
Evaluation at $p$ gives $\rho(KH)=\rho(K)\rho(H)$.
Conjugation gives the assertion for $\ell$. The same trace
argument on the left action of a factor $P$ shows that for
any projection $f\in P$ and $P$-$N$ bimodule $K$,
\begin{equation}\label{cut}
                          \rho(fK)=\tau_P(f)\rho(K).
\end{equation}
Here the right algebra remains $N$.

\begin{proposition}[Realization of amplified finite-dimensional inclusions]\label{realize}
Let $P$ be a $\II$ factor and let $(V_i)$ and $(W_j)$ be finite
families of simple bifinite $P$-$N$ and $P$-$M$ bimodules,
respectively, inequivalent within each family. Suppose
\begin{equation}\label{mod}
 V_iX\simeq\bigoplus_j W_j^{\oplus g_{ij}},\qquad
 W_j\overline X\simeq\bigoplus_i V_i^{\oplus g_{ij}} .
\end{equation}
If $GG^t$ is irreducible and $d$ is integral, there is a unique
pair of positive integral vectors satisfying \eqref{spec} with
$a$ primitive. If these data admit a basis after amplification,
then $M$ has a cyclic unitary orthonormal basis over $N$.
\end{proposition}
\begin{proof}
Write $\rho(V)$ and $\rho(W)$ for the column vectors of
dimensions. Additivity and multiplicativity in \eqref{mod} give
\[
 G\rho(W)=\rho(V),\qquad G^t\rho(V)=d\rho(W),\qquad
 GG^t\rho(V)=d\rho(V).
\]
The eigenspace of $GG^t$ for $d$ is one-dimensional by
Perron--Frobenius. Since $GG^t-dI$ has integral entries, its
kernel has a rational basis. Clearing denominators and dividing
by the greatest common divisor gives the unique primitive
positive integral vector $a$ on this ray. Put $b=G^ta$. Then
\eqref{spec} holds, and for some $\lambda>0$,
\begin{equation}\label{scale}
              \rho(V_i)=\lambda a_i,\qquad
              \rho(W_j)=\lambda b_j/d .
\end{equation}

Fix an amplification $c$ admitting a basis and set
$K=\bigoplus_i V_i^{\oplus ca_i}$. By \eqref{mod}, the
multiplicity of $W_j$ in $KX$ is $\sum_i ca_i g_{ij}=cb_j$.
Consequently the inclusion
\[
       \End_{P-N}(K)\ \subset\ \End_{P-M}(KX),
       \qquad T\longmapsto T\otimes1_X
\]
is \eqref{model} as an inclusion of algebras. Indeed a matrix
on the $V_i$-multiplicity space occurs once for every edge
from $i$ to $j$ in the $W_j$-multiplicity space.
The common right dimension of $K$ and $KX$ is
$D=c\lambda\|a\|_2^2$. With normalized right dimension traces,
minimal projections in blocks $i$ and $j$ have traces
$\rho(V_i)/D$ and $\rho(W_j)/D$. By \eqref{scale} these are
exactly the weights of \eqref{model}.

It remains to put this inclusion inside $N\subset M$.
Increasing $c$ by an integral factor if necessary, we can assume
$D\ge1$. Choose a projection $f\in P$ with $\tau_P(f)=1/D$.
Then $\rho(fK)=1$ by \eqref{cut}. The dimension classification
of right modules over a finite factor gives a right module unitary
$fK\simeq L^2(N)$. Concretely, the projection defining $fK$
in a matrix algebra over $N$ is equivalent to a diagonal matrix
unit since their unnormalized traces are both one. The left
action of $fPf$ now has image a subfactor $Q$ in
$\End_{-N}(L^2(N))=N$. Tensoring the identification with $X$
identifies $f(KX)$ with $L^2(M)$ with this same action of $Q$.

We spell out why compression loses no endomorphisms. Choose
finitely many partial isometries $v_l\in P$ with $v_l^*v_l\le f$
and $\sum_l v_lv_l^*=1$. They exist by partitioning the identity
into projections of trace at most $\tau_P(f)$. If $T$ is a
bimodule endomorphism on $fK$, extend it by zero on $(1-f)K$
and set $\widetilde T=\sum_l v_lTv_l^*$. For $x\in P$,
\[
 x\widetilde T=\sum_{k,l}v_k(v_k^*xv_l)T v_l^*
        =\sum_{k,l}v_kT(v_k^*xv_l)v_l^*=\widetilde T x ,
\]
because $v_k^*xv_l\in fPf$. Also $f\widetilde T f=T$ since
$f v_l=f v_l f$ and $\sum_l f v_l v_l^*f=f$. Extending the
compression of a $P$-linear map recovers that map by the same
sum. This proves the claim for $K$, and the identical argument
for $KX$ commutes with $T\mapsto T\otimes1_X$.

We have thus identified the endomorphism inclusion with
$Q'\cap N\subset Q'\cap M$. By \eqref{cut}, the dimension of
every submodule cut out by a bimodule projection scales by
$1/D$ on compression. Hence normalized traces are preserved.
The restriction of $E_N$ takes values in $Q'\cap N$ by
bimodularity and must be the expectation $E_c$ computed above.
The transported unitaries commute with $Q$, which contains a
unital copy of $\mat d$. Lemma~\ref{matrixtrick} finishes the
proof.
\end{proof}

\section{Depth two}\label{depth}

The link between depth two and finite-dimensional quantum
symmetries provides some context for Theorem~\ref{A}. In the
irreducible case one obtains a finite-dimensional Kac algebra.
For a general finite-index depth-two inclusion, Nikshych and
Vainerman \cite{NV} endow $M'\cap M_2$ with a weak $C^*$-Hopf
algebra structure and realize $M$ as the fixed point algebra of
its action on $M_1$. We shall use the consequence of depth two
visible in the decomposition of $X\overline X X$. This lets us
keep track of the multiplicities of all the simple summands of
$X$ without choosing a quantum group action.

The two even parts of the inclusion are the categories $\Cat$
and $\Cat^\vee$ generated by $X\overline X$ and $\overline X X$,
respectively. We include finite sums and subobjects when taking
the generated categories. Finite depth means that there are only
finitely many simple objects up to isomorphism in these categories.
We first extract the arithmetic consequences of finite depth
that we will need again at index five.

\begin{lemma}\label{integral}
Suppose $N\subset M$ has finite depth and integer index $d$.
Both even parts are integral, the inclusion is extremal, and
for every projection
$p\in N'\cap M$,
\[
                   d\tau(p),\ d\tau(p)^2\in\mathbb Z .
\]

\end{lemma}
\begin{proof}
Let $Z$ be the indicated generator of either even part, and
write its simples as $T_i$, including the tensor unit. For an
object $S$ let $B_S(i,j)$ be the multiplicity of $T_j$ in
$T_iS$. The matrix $B_Z$ is symmetric by Frobenius reciprocity
since $Z\simeq\overline Z$. Each vertex is reached from the
unit in some power of $B_Z$ by generation. Thus $B_Z$ is
irreducible.

Both $\rho(Z)$ and $\ell(Z)$ equal $d$. Multiplicativity shows
that $(\rho(T_i))_i$ and $(\ell(T_i))_i$ are positive eigenvectors
of $B_Z$ for $d$. Their coordinates at the tensor unit are one,
so they agree. The rational kernel argument of
Proposition~\ref{realize}, with this normalization, shows that
all coordinates are rational. For each simple $T_j$ the same
positive vector is an eigenvector of $B_{T_j}$ for $\rho(T_j)$.
Thus $\rho(T_j)$ is an algebraic integer, and being rational is
an integer. It is the spectral radius of $B_{T_j}$, hence the
Frobenius--Perron dimension of $T_j$.

Now $N'\cap M=\End_{N-M}(X)$. If $Y$ is a subobject of
$(X\overline X)^r X$, then $\overline Y X$ is in $\Cat^\vee$.
The equality of its left and right dimensions gives
\begin{equation}\label{odd}
 \rho(\overline Y)=\rho(\overline Y X)
   =\ell(\overline Y X)=\rho(Y)d .
\end{equation}
For $Y=pX$ this reads $\ell(pX)=d\tau(p)$ because
$\rho(pX)=\tau(p)$. This proves extremality. Moreover, both
$\overline Y X$ and $\overline Y Y$ belong to $\Cat^\vee$.
Their dimensions are $d\tau(p)$ and $d\tau(p)^2$, proving the
integrality assertions.
\end{proof}

\begin{corollary}\label{sqfree}
If $N\subset M$ has finite depth and square-free integer index,
then it is irreducible.
\end{corollary}
\begin{proof}
For a projection $p\in N'\cap M$, Lemma~\ref{integral} implies that $\tau(p)$ is rational.
Writing it as $a/b$ in lowest terms, the second assertion gives
$b^2\mid d$. If $d$ is square-free this forces $b=1$, so $p$ is
zero or one.
\end{proof}

We next use depth two to control the sizes of the individual
matrix blocks. All vectors in the next statement have positive
integer coordinates.

\begin{lemma}\label{size}
At depth at most two and integer index $d$, the data in
Proposition~\ref{realize} can be chosen so that
\begin{equation}\label{bounds}
     a=n,\qquad b=Lm,\qquad LR=d,\qquad n_i\le L,\quad m_j\le R
\end{equation}
for some positive integers $L,R$.
\end{lemma}
\begin{proof}
Write $X=\bigoplus_i Y_i^{\oplus r_i}$, with $Y_i$ distinct
simples and $r_i>0$. The depth assumption means that every
simple summand of $X\overline X X$ already occurs in $X$.
Iterating, we see that the $Y_i$ exhaust the odd simples. It
also follows that every simple of $\Cat^\vee$ occurs in
$\overline X X$, since
$(\overline X X)^r=\overline X(X\overline X)^{r-1}X$ for $r\ge1$.

Take $P=M$, $V_i=\overline Y_i$, and let $W_j$ run through
the simples in $\Cat^\vee$. Set
$g_{ij}=\dim\Hom(W_j,\overline Y_i X)$. All summands of
$W_j\overline X$ lie among the $\overline Y_i$ by the preceding
paragraph and conjugation. Frobenius reciprocity identifies their
multiplicities with $g_{ij}$, giving \eqref{mod}. The tensor
unit occurs in each $\overline Y_iX$ with multiplicity $r_i$,
so every two source vertices have a common neighbour. In
particular $GG^t$ is irreducible.

Set $m_j=\rho(W_j)$. These numbers are integers by
Lemma~\ref{integral}. Also $\rho(\overline Y_i)=d\rho(Y_i)$
is an integer by \eqref{odd}. Write the vector of $\rho(Y_i)$
as a positive multiple of a primitive integral vector $n$.
Since $1=\rho(X)=\sum_i r_i\rho(Y_i)$, we have
\[
                   L=\sum_i r_i n_i,\qquad \rho(Y_i)=n_i/L .
\]
For every $i,l$ the even object $\overline Y_iY_l$ has integral
dimension $d n_i n_l/L^2$. Choose integers $v_i$ such that
$\sum_i v_i n_i=1$. Then
\[
                k:=\frac{d}{L^2}
                   =\sum_{i,l}v_iv_l\,\rho(\overline Y_iY_l)
                   \in\N .
\]
Put $R=kL$. The right dimensions of the $V_i$ are $Rn_i$,
so taking dimensions in the two equations of \eqref{mod} yields
\begin{equation}\label{rectangles}
                   G^t n=Lm,\qquad Gm=Rn .
\end{equation}
In particular $a=n,\ b=Lm$ satisfy \eqref{spec}.
We have $n_i\le\sum_l n_l\le L$. Taking the inner product
of the first equation of \eqref{rectangles} with $m$ and using
the second gives
\[
       L\|m\|_2^2=R\|n\|_2^2,\qquad
       \|m\|_2^2\le k L^2\le k^2L^2=R^2 .
\]
This gives the other required bound.
\end{proof}

\subsection*{The two Fourier sums}
Fix $G,n,m,L,R$ as above. There are two sums to control.
For unitarity we work with all incoming edges at a target vertex
$j$. For orthogonality over the smaller algebra we work with
all outgoing edges at a source vertex $i$. The two equalities
in \eqref{rectangles} provide the respective enumerations.
An auxiliary matrix factor will let us use both enumerations
in the same family of unitaries.

\begin{proposition}\label{stable}
Under \eqref{spec} and \eqref{bounds}, the inclusion
\eqref{model} has $LR$ orthonormal unitaries at some amplification.
\end{proposition}
\begin{proof}
For each $j$, partition $[Lm_j]$ into consecutive intervals
$\alpha_e+[n_i]$, one for each incoming edge $e:i\to j$.
For each $i$, partition $[Rn_i]$ into intervals
$\beta_e+[m_j]$, one per outgoing edge. Write
\begin{align}
 \alpha_e+z&=p_e(z)+L h_e(z),&
 (p_e(z),h_e(z))&\in[L]\times[m_j],\quad z\in[n_i],\label{col}\\
 \beta_e+q&=f_e(q)+R s_e(q),&
 (f_e(q),s_e(q))&\in[R]\times[n_i],\quad q\in[m_j].\label{row}
\end{align}
For fixed $j$, the map $(e,z)\mapsto(p_e(z),h_e(z))$ is a
bijection onto $[L]\times[m_j]$, since $\alpha_e+z$ enumerates
$[Lm_j]$ once. For fixed $i$, $(e,q)\mapsto(f_e(q),s_e(q))$
is similarly a bijection onto $[R]\times[n_i]$. On each single
edge $p_e$ is injective since $0\le z<n_i\le L$. Likewise $f_e$
is injective since $m_j\le R$. This is where the bounds in
\eqref{bounds} enter.

Let $D$ be the least common multiple of the $n_i$ and $m_j$.
On $\mathcal H=\ell^2(\Omega)$, where
$\Omega=\mu_D^{[L]\times[R]}$ and $\mu_D$ is the group of
$D$th roots of unity, let $Z_{p,f}$ be multiplication by the
coordinate $\omega_{p,f}$. We use $c=\dim\mathcal H=D^{LR}$.
For every edge there is a single permutation unitary $W_e$ such that
\begin{equation}\label{switch}
 A_{e,z,q}:=\zeta_{m_j}^{q h_e(z)}Z_{p_e(z),q}W_e
         =W_e\,\zeta_{n_i}^{z s_e(q)} Z_{z,f_e(q)}
 \quad(z\in[n_i],\ q\in[m_j]).
\end{equation}
Indeed, prescribe part of a bijection $T_e$ of $\Omega$ by
\[
 (T_e\omega)_{z,f_e(q)}
 =\zeta_{m_j}^{q h_e(z)}\zeta_{n_i}^{-z s_e(q)}
          \omega_{p_e(z),q}.
\]
This prescription involves $n_i m_j$ distinct input coordinates
by injectivity of $p_e$, and the same number of distinct output
coordinates by injectivity of $f_e$. All lie in $[L]\times[R]$
because $q<m_j\le R$ and $z<n_i\le L$. The multipliers belong
to $\mu_D$. Match the remaining coordinates bijectively, with
multiplier one. This gives a bijection of $\Omega$, and hence a
permutation unitary $W_e\xi=\xi\circ T_e$. Indeed,
\[
 (W_e Z_{z,f_e(q)}\xi)(\omega)
     =(T_e\omega)_{z,f_e(q)}\,\xi(T_e\omega).
\]
Multiplication by $\zeta_{n_i}^{z s_e(q)}$ now gives the first
expression in \eqref{switch} applied to $\xi$. In particular
the same $W_e$ works for all pairs $(z,q)$ on the edge.

In block $j$ use rows $(r,q)\in[L]\times[m_j]$ and columns
$(e,z)$ as in \eqref{col}, with entries acting on $\mathcal H$.
For $x\in[L]$ and $y\in[R]$ set
\[
 (U_{x,y}^{(j)})_{(r,q),(e,z)}
  =\frac{\zeta_L^{r(x+p_e(z))}\zeta_R^{y f_e(q)}}{\sqrt{Lm_j}}\,
       A_{e,z,q},\qquad U_{x,y}=\bigoplus_j U_{x,y}^{(j)} .
\]
There are $Lm_j$ block rows and $Lm_j$ block columns, each of
size $c$. The columns are grouped by edges in the order needed
for \eqref{model}. The row coordinates are free to be chosen
independently since only products $(U_{x,y}^{(j)})^*U_{x',y'}^{(j)}$
will be compressed.

\smallskip
\noindent\emph{Unitarity in each block.}
Fix \(j,x,y\) and two block columns \((e,z),(e',z')\). Their inner
product is
\[
 \frac1{Lm_j}\sum_{r,q}
 \zeta_L^{\,r(p_{e'}(z')-p_e(z))}
 \zeta_R^{\,y(f_{e'}(q)-f_e(q))} A_{e,z,q}^* A_{e',z',q}.
\]
Summing over \(r\) gives zero unless \(p_{e'}(z')=p_e(z)\).
In that case the two coordinate multipliers in the left expression of
\eqref{switch} cancel. Also \(f_{e'}(q)-f_e(q)\equiv\beta_{e'}-\beta_e
\pmod R\). Thus the inner product reduces to
\[
 \zeta_R^{\,y(\beta_{e'}-\beta_e)} W_e^* W_{e'}
 \frac1{m_j}\sum_{q=0}^{m_j-1}
 \zeta_{m_j}^{\,q(h_{e'}(z')-h_e(z))}.
\]
This vanishes unless the quotient labels also coincide. Equality of
both labels in \eqref{col} implies \((e,z)=(e',z')\), in which case
the inner product is \(I_{\mathcal H}\). Each square matrix is unitary.

\smallskip
\noindent\emph{Orthogonality over the smaller algebra.}
Fix \(i\) and \(z,z'\in[n_i]\). In the \((z,z')\)-entry of the
\(i\)th block of \(E_c(U_{x,y}^* U_{x',y'})\) only pairs with the
same edge occur. By \eqref{col},
\(p_e(z')-p_e(z)\equiv z'-z\pmod L\).
Using \eqref{model} and summing first over \(r\), we obtain
\begin{equation}\label{gram}
 \frac{\mathbf1_{\{x'+z'\equiv x+z\pmod L\}}}{Rn_i}
 \sum_{e:i\to j}\sum_{q\in[m_j]}
    \zeta_R^{(y'-y) f_e(q)} A_{e,z,q}^* A_{e,z',q}.
\end{equation}
Indeed \(m_j/(Rn_i)\) from the expectation multiplies
\(L/(Lm_j)\) from the row sum. The right expression in \eqref{switch}
now cancels \(W_e^*W_e\), giving
\[
 A_{e,z,q}^* A_{e,z',q}
  =\zeta_{n_i}^{(z'-z)s_e(q)}
       Z_{z,f_e(q)}^*Z_{z',f_e(q)} .
\]
By the bijection in \eqref{row}, the double sum in \eqref{gram} is
\[
 \sum_{f=0}^{R-1}\zeta_R^{(y'-y)f}Z_{z,f}^*Z_{z',f}
 \sum_{s=0}^{n_i-1}\zeta_{n_i}^{(z'-z)s}.
\]
The inner sum vanishes unless \(z=z'\). When \(z=z'\), the coordinate
multipliers cancel, the outer Fourier sum gives \(R\delta_{yy'}\),
and the indicator in \eqref{gram} becomes \(\delta_{xx'}\).
This proves
\[
 E_c(U_{x,y}^* U_{x',y'})=\delta_{xx'}\delta_{yy'}\id .
 \qedhere
\]
\end{proof}

\begin{example}[The two cancellations in order two]
Take $G$ to be the $2\times2$ matrix of ones, $n=m=(2,2)^t$
and $L=R=2$. These data satisfy \eqref{rectangles}. We have
used a common multiple of the primitive dimension vectors to
make both quotient labels visible. The inclusion before amplification
is $\mat2\oplus\mat2\subset\mat4\oplus\mat4$, with the same
block diagonal embedding in each summand. Label the vertices on
each side by $0,1$. For the edge $(i,j)$ put
$\alpha_{ij}=2i$ and $\beta_{ij}=2j$. Then
\[
 p_{ij}(z)=z,\quad h_{ij}(z)=i,\qquad
 f_{ij}(q)=q,\quad s_{ij}(q)=j .
\]
Here $\Omega=\{\pm1\}^{[2]\times[2]}$ has sixteen points. The map
$(T_{ij}\omega)_{z,q}=(-1)^{qi+zj}\omega_{z,q}$ is an involution.
Writing $W_{ij}$ for pullback by this map, we have
\[
 A_{ij,z,q}=(-1)^{qi}Z_{z,q}W_{ij}
           =(-1)^{zj}W_{ij}Z_{z,q},\qquad
 (U_{x,y}^{(j)})_{(r,q),(i,z)}
 =\tfrac12(-1)^{r(x+z)+yq} A_{ij,z,q}.
\]
In the inner product of two columns, summing over $r$ forces
$z=z'$. The first formula for $A$ then leaves the factor
$\frac12\sum_q(-1)^{q(i'-i)}=\delta_{ii'}$ multiplying
$W_{ij}^*W_{i'j}$. For the expectation, the source $i$ is fixed
and the two target blocks have equal weight. The second formula
gives the $(z,z')$ entry at $i$ as
\[
 \frac{\mathbf{1}_{\{x+z=x'+z'\bmod 2\}}}{4}
 \sum_{q=0}^1(-1)^{(y'-y)q} Z_{z,q}^*Z_{z',q}
 \sum_{j=0}^1(-1)^{(z'-z)j}.
\]
The last sum forces $z=z'$, after which the first sum forces
$y=y'$ and the indicator forces $x=x'$. Thus the two expressions
for the same operator perform different tasks even in this small example.
\end{example}

The amplification $D^{LR}$ in Proposition~\ref{stable} provides
room for all the coordinate permutations at once. We make no
claim of optimality. It would be interesting to determine the
least amplification for the data in \eqref{bounds}, in particular
when one can take $c=1$ in the original inclusion \eqref{model}.

\begin{proof}[Proof of Theorem~\ref{A}]
Necessity follows from Proposition~\ref{necessary}. Suppose
$d$ is integral. Lemma~\ref{size} supplies the bimodules for
Proposition~\ref{realize} and the bounds for
Proposition~\ref{stable}. The latter gives $LR=d$ orthonormal
unitaries after amplification. Proposition~\ref{realize}
transports these unitaries into a relative commutant in $M$
and then produces the required cyclic basis.
\end{proof}

\section{Weakly group-theoretical even parts}\label{category}

We turn to Theorem~\ref{B}. In a category graded by a finite group,
restriction to the neutral component decomposes a module functor
into smaller functors. The corresponding inclusion matrix breaks
up into blocks. The main issue is to combine bases for the blocks
when the local indices differ. We first solve this matrix problem.

\subsection*{Combining the blocks}
For data $(G,a,b)$ satisfying \eqref{spec}, partition the source
vertices into sets $I_\alpha$ and the target vertices into sets
$J_\beta$. Use subscripts to denote the corresponding subvectors.
Suppose each nonzero block $G_\epsilon$, $\epsilon=(\alpha,\beta)$,
satisfies
\begin{equation}\label{scalars}
 G_\epsilon^t a_\alpha=s_\epsilon b_\beta,\qquad
 G_\epsilon b_\beta=t_\epsilon a_\alpha
\end{equation}
for positive scalars $s_\epsilon,t_\epsilon$. Both scalars are
rational. The block has integral vectors $a_\alpha$ and
$s_\epsilon b_\beta=G_\epsilon^t a_\alpha$ and index
$d_\epsilon=s_\epsilon t_\epsilon$. Indeed,
$G_\epsilon G_\epsilon^t a_\alpha=d_\epsilon a_\alpha$, so
$d_\epsilon$ is a rational algebraic integer. We omit zero
blocks from all sums.

\begin{proposition}[Gluing amplified unitary bases]\label{glue}
Suppose $\|a_\alpha\|_2$ is independent of $\alpha$. If the
data $(G_\epsilon,a_\alpha,s_\epsilon b_\beta)$ admit a basis
after amplification for every nonzero block, then $(G,a,b)$
admits a basis after amplification.
\end{proposition}
\begin{proof}
Summing \eqref{scalars} in each column and each row, respectively,
and using \eqref{spec}, we find
\begin{equation}\label{sums}
           \sum_\alpha s_{\alpha\beta}=1,\qquad
           \sum_\beta t_{\alpha\beta}=d .
\end{equation}
We will use the first identity to divide the matrix space at each
target, and the second to divide the $d$ Fourier frequencies at
each source. This requires integral lengths.

Fix a column $\beta$. Write $s_{\alpha\beta}=k_{\alpha\beta}/L_\beta$
with the $k_{\alpha\beta}$ positive integers of greatest common
divisor one and $L_\beta=\sum_\alpha k_{\alpha\beta}$.
Pairing the two equations in \eqref{scalars} with $b_\beta$
and $a_\alpha$ gives
\[
 s_{\alpha\beta}\|b_\beta\|_2^2
       =\langle a_\alpha,G_{\alpha\beta}b_\beta\rangle
       =t_{\alpha\beta}\|a_\alpha\|_2^2.
\]
In particular
\[
  d_{\alpha\beta}= k_{\alpha\beta}^2 q_\beta,\qquad
  q_\beta=\frac{\|b_\beta\|_2^2}
           {L_\beta^2\|a_\alpha\|_2^2}.
\]
Here $q_\beta$ is independent of $\alpha$ by hypothesis.
Its reduced denominator divides every $k_{\alpha\beta}^2$,
and is therefore one. For a block $\epsilon=(\alpha,\beta)$
abbreviate $k=k_\epsilon$ and $L=L_\beta$. We have proved
\begin{equation}\label{lengths}
      n_\epsilon=k q_\beta\in\N,\qquad
      d_\epsilon=k n_\epsilon,\qquad
      t_\epsilon=L n_\epsilon .
\end{equation}
For each fixed row $\alpha$ choose consecutive intervals
$B_\epsilon+[t_\epsilon]$ partitioning $[d]$. This is possible
by \eqref{sums} and \eqref{lengths}.

By the discussion following \eqref{model} we can choose a
common amplification $c$ for which every local inclusion has a
partition of unity by projections
\[
 P^\epsilon_{p,y}\qquad (p\in[n_\epsilon],\ y\in[k]),
 \qquad
 E^\epsilon_c(P^\epsilon_{p,y})=(k n_\epsilon)^{-1}\id .
\]
Here $E^\epsilon_c$ is the expectation for the local data.
In fact we first pass from each local basis to its partition
and then take a common multiple of the finitely many
amplifications so obtained.

For $j\in J_\beta$ let $K_{\epsilon j}$ be the sum of the
column spaces in target $j$ corresponding to edges from
$I_\alpha$. Its dimension is $c s_\epsilon b_j=c k b_j/L$.
The local projections in block $j$ act on this space.
Choose a further common amplification $h$ divisible by all
$k_\epsilon$. Using the factorization of the amplification space
$\C^h$ alone, identify
\begin{equation}\label{slots}
 \C^h\otimes K_{\epsilon j}
   \simeq \C^k\otimes(\C^{h/k}\otimes K_{\epsilon j})
   \simeq \C^k\otimes F_j,\qquad \dim F_j=ch b_j/L .
\end{equation}
The last dimension is independent of $\alpha$. Hence the full
space at $j$ is $\C^L\otimes F_j$. Assign the same $k$ coordinate
positions in $\C^L$ to $\epsilon$ for every $j\in J_\beta$.
The last identification in \eqref{slots} may depend on $j$ and
$\epsilon$. We shall see why these choices disappear.

Put $Z_k=\op{diag}(\zeta_k^z)_{z\in[k]}$. For $s\in[d]$ define
the local unitary, expressed in the middle coordinates of
\eqref{slots}, by
\begin{equation}\label{phases}
 V_{s,\epsilon}
   =\sum_{p,y}\zeta_d^{s(B_\epsilon+Lp)}
      Z_k^y\otimes1_{h/k}\otimes P^\epsilon_{p,y}.
\end{equation}
The projections in the last factor are orthogonal and sum to
one, so each summand acts by a unitary on its own subspace.
With $\mathcal F_L=L^{-1/2}(\zeta_L^{rz})_{r,z\in[L]}$ put
\[
 U_s^{(j)}=
 \left(\op{diag}(\zeta_d^{sr})_{r\in[L]}\mathcal F_L
                 \otimes 1_{F_j}\right)
 \left(\bigoplus_{\alpha} V^{(j)}_{s,\alpha\beta}\right),
 \qquad U_s=\bigoplus_j U_s^{(j)} .
\]
Every $U_s$ is unitary. To check orthogonality let
$\delta=s'-s$. In the compression of $U_s^*U_{s'}$ to the
columns of $\epsilon$, the middle factor is
$C_\epsilon\otimes1_{F_j}$, where $C_\epsilon$ is the
$k$-coordinate compression of
\[
  \mathcal F_L^*\op{diag}(\zeta_d^{\delta r})_{r\in[L]}
               \mathcal F_L .
\]
It is independent of $j\in J_\beta$ and all its diagonal entries
are $L^{-1}\sum_{r\in[L]}\zeta_d^{\delta r}$, since the entries
of $\mathcal F_L$ have modulus $L^{-1/2}$. The identity on $F_j$
pulls back to the identity on $\C^{h/k}\otimes K_{\epsilon j}$,
so the last identification in \eqref{slots} has no effect.
Thus the local compression, assembled over $j\in J_\beta$, is
\[
 V_{s,\epsilon}^*(C_\epsilon\otimes1\otimes1)V_{s',\epsilon}
 =\sum_{p,y}\zeta_d^{\delta(B_\epsilon+Lp)}
      Z_k^{-y} C_\epsilon Z_k^y\otimes 1_{h/k}\otimes P^\epsilon_{p,y}.
\]
All mixed terms vanish by orthogonality of the local projections.
The local expectation acts as the identity on the first two
factors and as $E_c^\epsilon$ on the third. Now
\[
   \frac1k\sum_{y\in[k]} Z_k^{-y}C_\epsilon Z_k^y
      =\left(\frac1L\sum_{r\in[L]}\zeta_d^{\delta r}\right)1_k ,
\]
because entry $(z,z')$ is multiplied by the average of
$\zeta_k^{(z'-z)y}$. The expectation of the compression is therefore
\begin{align*}
  \frac1{Ln_\epsilon}\sum_{p\in[n_\epsilon]}\sum_{r\in[L]}
           \zeta_d^{\delta(B_\epsilon+Lp+r)}\id
     &=\frac1{t_\epsilon}\sum_{x\in B_\epsilon+[t_\epsilon]}
           \zeta_d^{\delta x}\id .
\end{align*}

Finally take $i\in I_\alpha$. On an edge from $i$ to
$j\in J_\beta$ the local weight in \eqref{model} is
\[
       \frac{s_\epsilon b_j}{d_\epsilon a_i}
          =\frac{b_j}{t_\epsilon a_i},
       \qquad\text{whereas the full weight is }\frac{b_j}{da_i}.
\]
The global expectation thus sums the local expressions with
weights $t_\epsilon/d$. Cross terms between distinct source
sets never occur in a diagonal edge compression. The intervals
in row $\alpha$ partition $[d]$, so
\[
 E_{ch}(U_s^*U_{s'})_i
     =\frac1d\sum_{x\in[d]}\zeta_d^{\delta x}\id
     =\delta_{ss'}\id .
 \qedhere
\]
\end{proof}

\subsection*{The induction on graded extensions}
We recall the amount of module category theory we need. A finite
semisimple left module category $\Y$ over $\D$ has an action
$(Z,Y)\mapsto ZY$ compatible with tensor products and the unit.
A module functor respects this action. For representatives $Y_i$
of the simple objects write $(N_Z^\Y)_{il}$ for the multiplicity
of $Y_i$ in $Z Y_l$. We use columns for the inputs of this
matrix. Rigidity gives $N_{\overline Z}^\Y=(N_Z^\Y)^t$.
A \emph{dimension vector} is a positive vector $a$ satisfying
\[
                  N_Z^\Y a=\FP(Z)a\qquad(Z\in\D).
\]
Here $\FP$ denotes Frobenius--Perron dimension.
In an indecomposable module category any simple can be reached
from any other by acting with a suitable object. Indeed this
reachability is an equivalence relation by rigidity and tensor
product, and its classes give a direct sum decomposition by module
categories. Thus the sum of $N_Z^\Y$ over the simples of $\D$ is
irreducible, and the dimension vector is unique up to scale.
The same argument shows that a nonzero nonnegative vector
satisfying the dimension equations is strictly positive.

\begin{proposition}\label{nilpotent}
Let $\D$ be nilpotent and let $F:\Y\to\W$ be a nonzero
$\D$-module functor between indecomposable finite semisimple
module categories. Write $F(Y_i)\simeq\bigoplus_j W_j^{\oplus g_{ij}}$.
Suppose $a,b$ are positive integral dimension vectors of
$\Y,\W$ satisfying \eqref{spec}. Then $(G,a,b)$ admits a basis
after amplification.
\end{proposition}
\begin{proof}
We induct on the number of graded extensions. Over the category
of vector spaces an indecomposable module category has one
simple object, since the action preserves each isomorphism class
of simples up to multiplicity. Then $G=(g)$, $b=ga$ and $d=g^2$.
The inclusion is $\mat a\otimes1\subset\mat a\otimes\mat g$ with
expectation given by normalized trace on the last factor.
If $S$ is the cyclic shift and $Z=\op{diag}(\zeta_g^j)_{j\in[g]}$,
take $1_a\otimes S^rZ^s$, $r,s\in[g]$. In a product of the adjoint
of one with another, unequal shift exponents give zero diagonal.
For equal shift exponents the trace is the average of a character,
which is zero unless the diagonal exponents also agree.

Suppose $\D=\bigoplus_{h\in H}\D_h$ is faithfully graded by a
finite group $H$ and the assertion holds for $\D_1$. Thus
$\D_h\D_l\subset\D_{hl}$, $\overline{\D_h}=\D_{h^{-1}}$ and
every component is nonzero. On restriction to $\D_1$ write
$\Y=\bigoplus_\alpha\Y_\alpha$ and
$\W=\bigoplus_\beta\W_\beta$ as sums of indecomposable module
categories. These are the partitions for Proposition~\ref{glue}.
Restriction of the dimension equations to $\D_1$ shows that
$a_\alpha,b_\beta$ are dimension vectors on the components.

We first show that $H$ acts transitively on the components of
$\Y$. For a simple $Y$ in $\Y_\alpha$ and a simple $Z\in\D_h$,
the object $ZY$ is nonzero since $\overline ZZ$ contains the
unit. Define $h\alpha$ to be the component of a simple summand
of $ZY$. To check independence of the choices, take
$U_i$ simple in $Z_iY_i$ for $i=1,2$, with $Z_i\in\D_h$
and $Y_1,Y_2\in\Y_\alpha$ simple. There exists $T\in\D_1$
with $Y_2$ a summand of $TY_1$. Reciprocity puts $Y_1$ in
$\overline Z_1U_1$, so $U_2$ is a summand of
$(Z_2T\overline Z_1)U_1$. Since $Z_2T\overline Z_1\in\D_1$,
both $U_i$ lie in the same component. Associativity gives the
group law, and the neutral component fixes every $\alpha$.
The sum over any orbit is a $\D$-submodule category. Hence
there is only one orbit.

For simple $Z\in\D_h$, let $T$ now denote the block of $N_Z^\Y$
from $\Y_\alpha$ to $\Y_{h\alpha}$. No other component maps
into $\Y_{h\alpha}$ under $Z$, because $h$ acts by a permutation.
The dimension equations for $Z$ and its dual give
\[
 Ta_\alpha=\FP(Z)a_{h\alpha},\qquad
 T^t a_{h\alpha}=\FP(Z)a_\alpha .
\]
Pairing the first identity with $a_{h\alpha}$ and the second
with $a_\alpha$ yields
$\FP(Z)\|a_{h\alpha}\|_2^2=\FP(Z)\|a_\alpha\|_2^2$.
Transitivity gives the equal norm hypothesis of Proposition~\ref{glue}.

For each nonzero block $\epsilon=(\alpha,\beta)$, restrict $F$
to $\Y_\alpha$ and project to $\W_\beta$. This defines a
$\D_1$-module functor whose matrix on column vectors is
$G_\epsilon^t$. The functor property gives
\[
 N_Z^{\W_\beta}G_\epsilon^t=G_\epsilon^t N_Z^{\Y_\alpha},
 \qquad
 N_Z^{\Y_\alpha}G_\epsilon=G_\epsilon N_Z^{\W_\beta}
 \qquad(Z\in\D_1),
\]
where the second equality is obtained by transposing the first
for $\overline Z$. Consequently $G_\epsilon^t a_\alpha$ and
$G_\epsilon b_\beta$ are nonzero nonnegative solutions of the
dimension equations on the two components. By uniqueness they
are positive multiples of $b_\beta$ and $a_\alpha$, giving
\eqref{scalars}. In particular the integral pair
$a_\alpha,G_\epsilon^t a_\alpha$ satisfies \eqref{spec} for the
local index $d_\epsilon$. The induction hypothesis applies to
each nonzero block. Proposition~\ref{glue} now gives the conclusion.
\end{proof}

\subsection*{Realizing the Morita dual}
To apply Proposition~\ref{realize} we must realize the functor
by tensoring with the given bimodule $X$. We therefore keep $N$
fixed throughout the change of categories. Write $\operatorname{add}$
for closure under isomorphisms, finite direct sums and summands.

\begin{lemma}[Realization of the Morita dual]\label{dual}
Let $\Cat$ be a full unitary fusion subcategory of the category
of bifinite $N$-$N$ bimodules, closed under subobjects. Let $A$
be a connected separable algebra in $\Cat$. There is an irreducible
finite-index extension $N\subset P$ such that, for $L={}_PL^2(P)_N$,
we have $A\simeq\overline L L$ as algebras and a tensor equivalence
\[
 {}_A\Cat_A\simeq
 \D:=\operatorname{add}\{LZ\overline L:Z\in\Cat\}
 \ \subseteq\operatorname{Bimod}(P).
\]
Here $ {}_A\Cat_A$ denotes the category of $A$-$A$ bimodule objects
with tensor product over $A$.
\end{lemma}
\begin{proof}
Write $m$ and $\eta$ for multiplication and unit. Separability
means that $m$ admits an $A$-$A$ linear section, and connectedness
means $\dim\Hom(\id,A)=1$. By the unitarization theorem of
Giorgetti, Yuan and Zhao \cite{GYZ}, we may replace $A$ by an
isomorphic algebra carrying a $Q$-system structure. Transport
of both actions along an algebra isomorphism preserves the
balanced tensor product. The realization theorem of
Falguières and Raum \cite[Proposition~4.8]{FR} gives the
asserted extension and identifies $A$ with $ {}_NL^2(P)_N$.
We use the normalization in which the unit is the inclusion
of $L^2(N)$ and multiplication on bounded vectors is multiplication
in $P$. The space of $N$-central vectors in $L^2(P)$ is
$L^2(N'\cap P)$, so connectedness gives irreducibility.

For $H\in\D$ put $R(H)=\overline L H L$. This is restriction
of both actions to $N$, equipped with the two $A$-actions induced
by the left and right actions of $P$. On generators we have
\[
 R(LZ\overline L)=AZA,\qquad R(L^2(P))=A .
\]
Thus $R$ takes values in $ {}_A\Cat_A$. The category $\D$ contains
the unit by coevaluation into $L\overline L$. It is closed under
duals and tensor products, the latter by the identification
$(LZ\overline L)(LT\overline L)\simeq L(ZAT)\overline L$.

To check full faithfulness first take a free source. For $Z\in\Cat$
and $H\in\D$ there are natural isomorphisms
\[
\begin{aligned}
 \Hom_{P-P}(LZ\overline L,H)
 &\simeq \Hom_{N-N}(Z,\overline L H L)\\
 &\simeq \Hom_{A-A}(AZA,R(H)).
\end{aligned}
\]
The first is Frobenius reciprocity on both sides. In the
induction model it restricts an intertwiner to
$\widehat1\otimes Z\otimes\widehat1$. The second extends a map
$g:Z\to R(H)$ by the two actions, sending $a\otimes z\otimes b$
to $a\,g(z)b$ on bounded vectors. Its inverse is composition
with $\eta\otimes 1_Z\otimes\eta$. Thus the composite is precisely
restriction of the original intertwiner. Passing to corners proves
full faithfulness on all of $\D$.

For essential surjectivity let $\sigma:A\to AA$ be a bimodule
section of $m$ and put $e=\sigma\eta$. Then $me=\eta$ and
$(m\otimes1)(1\otimes e)=(1\otimes m)(e\otimes1)$.
For an $A$-$A$ bimodule $U$ with actions $\lambda,\rho$, the map
\[
 U\xrightarrow{\,e\otimes1_U\otimes e\,} AAUAA
 \xrightarrow{\,1_A\otimes(\rho\circ(\lambda\otimes1_A))\otimes1_A\,}
 AUA
\]
is a bimodule section of the two-sided action $AUA\to U$.
Indeed the centrality identity for $e$ moves each outer action
through this map, and applying the two actions multiplies
each copy of $e$ to the unit. Thus $U$ is a retract of a free
object. Full faithfulness lifts the corresponding idempotent
to $\D$, where it splits by semisimplicity.

Finally the balanced map
$R(H)\otimes_A R(K)\to R(H\otimes_P K)$ comes from fusion
over $P$ on bounded tensors. For $H=LZ\overline L$ and
$K=LT\overline L$ it is the isomorphism
\[
 (AZA)\otimes_A(ATA)\longrightarrow AZATA
\]
multiplying the adjacent copies of $A$. Inserting the unit at
the balancing position gives its inverse by the balancing
relation. Naturality passes the isomorphism to direct summands.
For three free objects both composites multiply the same two
adjacent pairs, so associativity follows. The unit constraints
are the two actions of $A$. This proves the tensor equivalence.
For the general $Q$-system formalism see \cite{CHJP}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Let $\Cat$ be the $N$-$N$ even part. Choose an indecomposable
left $\Cat$-module category $\mathcal M$ whose dual is nilpotent.
A simple object $m_0$ of $\mathcal M$ generates $\mathcal M$ by
indecomposability. Its internal endomorphism algebra $A$ represents
\[
 Z\longmapsto\Hom_{\mathcal M}(Zm_0,m_0).
\]
Thus its multiplicity at a simple $T$ is
$\dim\Hom_{\mathcal M}(Tm_0,m_0)$. Composition of evaluations
defines multiplication, and the identity of $m_0$ defines the
unit. Schur's lemma gives connectedness. By the semisimple module
category theorem \cite{O,ENO}, $A$ is separable and $\mathcal M$
is equivalent to the category $\Cat_A$ of right $A$-modules.

Under this equivalence a module endofunctor $F_0$ is determined
by $F_0(A)$. Applying $F_0$ to $AA\to A$ supplies a left
$A$-action on this right module. The natural map
$U\otimes_A F_0(A)\to F_0(U)$, induced by applying $F_0$ to
the action of $U$, is an isomorphism on free modules $ZA$ by
the module functor constraint, hence on their summands by
separability. Natural module transformations are correspondingly
determined by bimodule maps at $A$. Thus composition corresponds
to tensor product of bimodules in reverse order. Reversal preserves
nilpotence, since it replaces each grading group by its opposite.
Lemma~\ref{dual} realizes this nilpotent category as $\D$ over a
factor $P$ containing $N$.

Let $\Y$ consist of the summands of $LZ$ with $Z\in\Cat$, and
let $\W$ consist of the summands of $LZX$. Both are finite
semisimple, since it suffices to decompose these expressions
for the finitely many simple $Z$. They are left $\D$-module
categories. Indeed on generators the two actions are
\[
 (LT\overline L)(LZ)\simeq L(TAZ),\qquad
 (LT\overline L)(LZX)\simeq L(TAZ)X ,
\]
and $TAZ\in\Cat$. The module associativity constraints are
inherited from fusion of bimodules. Take representatives
$V_i,W_j$ of their simples. Tensoring on the right by $X$ defines
a module functor $F:\Y\to\W$ by associativity. Moreover
$W_j\overline X$ belongs to $\Y$ because $X\overline X\in\Cat$.
The natural isomorphism
\[
             \Hom(V_iX,W_j)\simeq\Hom(V_i,W_j\overline X)
\]
now gives precisely the multiplicities in \eqref{mod}.

To see indecomposability, $V_l\overline V_i$ belongs to $\D$
and $V_l$ is a summand of $(V_l\overline V_i)V_i$, since
$\overline V_iV_i$ contains the unit. Likewise
$W_k\overline W_j$ belongs to $\D$ because the middle factor
$X\overline X$ lies in $\Cat$, and the same reasoning applies.

We also need the connectedness of the graph of $F$. The
adjoint functor is $F^*(W)=W\overline X$ by reciprocity.
On the free abelian groups of simple classes, $F$ and $F^*$
have matrices $G^t$ and $G$, respectively. Thus the graph
is controlled by $F^*F$, or equivalently by the right action
of $X\overline X$ on $\Y$.
The object $\overline V_iV_l$ belongs to $\Cat$ and $V_l$
occurs in $V_i(\overline V_iV_l)$. Choose a simple constituent
$Z$ of $\overline V_iV_l$ with $V_l$ in $V_iZ$. By generation,
$Z$ occurs in $(X\overline X)^r$ for some $r$. By \eqref{mod}
the multiplicity of $V_l$ in $V_i(X\overline X)^r$ is
$((GG^t)^r)_{il}$. This proves irreducibility.

Proposition~\ref{realize} supplies positive integral vectors $a,b$
satisfying \eqref{spec} and proportional to $\rho(V),\rho(W)$
respectively. They are dimension vectors in our column convention.
Indeed $\rho$ is a positive dimension function on $\D$, hence
coincides there with $\FP$. Taking dimensions in $ZV_i$ gives
$(N_Z^\Y)^t\rho(V)=\FP(Z)\rho(V)$. Replacing $Z$ by its dual
removes the transpose, and similarly for $\W$.
Proposition~\ref{nilpotent} gives a basis after amplification,
and Proposition~\ref{realize} gives the cyclic basis in $M$.
\end{proof}

\begin{corollary}\label{eno}
A finite-depth integer-index subfactor without a cyclic unitary
basis would have integral unitary even parts which are not weakly
group-theoretical. In particular the existence of such a subfactor
would answer Question~2 of \cite[\S11]{ENO} affirmatively.
\end{corollary}
\begin{proof}
Lemma~\ref{integral} proves integrality of both even parts.
If the $N$-$N$ even part were weakly group-theoretical,
Theorem~\ref{B} would give a cyclic basis. The same conclusion
would follow if the $M$-$M$ even part had this property. Indeed
the two categories are Morita equivalent via the odd bimodules,
and the property of being Morita equivalent to a nilpotent
category is invariant under Morita equivalence.
\end{proof}

In particular, a finite-depth counterexample to either
Question~\ref{popa} or Question~\ref{extremal} would have the
consequence stated in Corollary~\ref{eno}, since a cyclic basis
is a unitary orthonormal basis. This argument gives no converse.

\section{Orthogonal subalgebras and applications}\label{applications}

We first record an additional feature of the constructions, then
give criteria for applying Theorem~\ref{B} to a given inclusion.

\begin{corollary}\label{strength}
Under the hypotheses of Theorem~\ref{A} with integer index, or
of Theorem~\ref{B}, there is a cyclic basis whose generator
commutes with a $\II$ subfactor of $N$. There is also a basis
of symmetries containing $1$.
\end{corollary}
\begin{proof}
Both proofs end with Proposition~\ref{realize}. Before the shift
its unitaries commute with a $\II$ factor $Q\subset N$.
Choose the matrix units for the shift in a unital copy
$B\simeq\mat d$ in $Q$. The generator $D_0^*SD_0$ then commutes
with $B'\cap Q$, a $\II$ factor since it is isomorphic to a
minimal matrix corner of $Q$. Choose the matrix units of
Lemma~\ref{sym} in this commutant.
\end{proof}

\subsection*{Prescribing the algebra spanned by a basis}
For $A=\bigoplus_{\alpha=1}^r\mat{n_\alpha}$ of complex dimension
$d=\sum_\alpha n_\alpha^2$, let
\[
 \tau_A(a)=\frac1d\sum_\alpha n_\alpha\Tr(a_\alpha).
\]
This is the normalized trace of the left regular representation.
Indeed each block acts on its $n_\alpha$ columns separately.
The trace is also the Markov trace for $\C\id\subset A$.

\begin{theorem}[Orthogonal finite-dimensional subalgebras]\label{complement}
Suppose $[M:N]=d\in\N$ and either the depth is at most two or
the depth is finite and the even part is weakly group-theoretical.
For every $d$-dimensional $C^*$-algebra $A$ there is a unital
injective $*$-homomorphism $\pi:A\to M$ satisfying
\[
 E_N(\pi(a))=\tau_A(a)\id\quad(a\in A),\qquad
 M=\operatorname{span}\pi(A)N=\operatorname{span}N\pi(A).
\]
The image commutes with a $\II$ subfactor of $N$. In particular,
it is the linear span of a unitary orthonormal basis for $M$ over $N$.
\end{theorem}
\begin{proof}
As in Corollary~\ref{strength}, choose orthonormal unitaries
$U_t$ commuting with $Q\subset N$ and matrix units $(e_{st})$
for a unital copy $B$ of $\mat d$ in $Q$. For $D_0=\sum_t e_{tt}U_t$
and a scalar matrix $T=\sum_{s,t}T_{st}e_{st}$, bimodularity gives
\begin{equation}\label{diagonal}
 E_N(D_0^*TD_0)=
 \sum_{s,t}T_{st}e_{st}E_N(U_s^*U_t)=\sum_t T_{tt}e_{tt}.
\end{equation}
Thus it suffices to represent $A$ faithfully in $B$ so that every
element has constant diagonal in these coordinates.

The unitary basis theorem of Crann, Kribs and Pereira \cite{CKP}
provides an orthonormal basis of unitaries for $(A,\tau_A)$.
For completeness, the following explicit choice also verifies the
trace normalization. Partition $[d]$ into consecutive intervals
$b_\alpha+[n_\alpha^2]$. For $t\in[d]$ define $w_t\in A$ by
\[
 (w_t^\alpha)_{pq}=
 n_\alpha^{-1/2}\zeta_{n_\alpha}^{pq}
 \zeta_d^{\,t(b_\alpha+n_\alpha p+q)},\qquad p,q\in[n_\alpha].
\]
Each block is a normalized Fourier matrix multiplied on the left
and right by diagonal unitaries. Further,
\[
 \tau_A(w_s^*w_t)=\frac1d\sum_\alpha
 \sum_{p,q\in[n_\alpha]}\zeta_d^{(t-s)(b_\alpha+n_\alpha p+q)}
 =\delta_{st},
\]
since every exponent label occurs exactly once. Dimension now
gives completeness in $L^2(A,\tau_A)$.

Represent $A$ on this space by left multiplication, using $(w_t)$
as the ordered basis, and identify the resulting matrix algebra
with $B$. The representation $\lambda$ is faithful since
$\lambda(a)\id=a$, and
\[
 \lambda(a)_{tt}=\tau_A(w_t^*aw_t)=\tau_A(a).
\]
Hence $\pi(a)=D_0^*\lambda(a)D_0$ has the required expectation
by \eqref{diagonal}. Taking traces shows that $\pi$ preserves
$\tau_A$. The images $\pi(w_t)$ are $d$ orthonormal unitaries
over $N$, so Proposition~\ref{necessary} gives the right span.
Taking adjoints gives the left span. Finally $B'\cap Q$ commutes
with both $D_0$ and $\lambda(A)$ and is a $\II$ factor.
\end{proof}

\begin{corollary}[Prescribed group law]\label{groups}
Under the hypotheses of Theorem~\ref{complement}, let $G$ be
any group of order $d$. There is a unitary orthonormal basis
$(v_g)_{g\in G}$ with $v_e=1$ and $v_gv_h=v_{gh}$.
\end{corollary}
\begin{proof}
Apply the theorem to $\C[G]$ with its usual involution.
Left translation by $g\ne e$ has no fixed point, so the normalized
regular trace of $g$ is zero. Thus $v_g=\pi(g)$ satisfies
$E_N(v_g^*v_h)=\delta_{g,h}\id$, and the multiplication law
follows from multiplicativity of $\pi$. Equivalently, indexing
the matrix units by $G$, one can take
\[
 v_g=D_0^*\left(\sum_{t\in G}e_{gt,t}\right)D_0 .
\]
Indeed \eqref{diagonal} reads off the fixed points of the translation.
\end{proof}

Taking $G$ cyclic recovers the original construction. If $d=n^2$,
taking $A=\mat n$ gives a full matrix algebra orthogonal to $N$.
In either case the spanning assertion is a statement about
multiplication as a linear map. It imposes no commutation
relation between $\pi(A)$ and $N$.

\subsection*{Regular inclusions}
The normalizers identify the even part directly, including in the
reducible case.

\begin{corollary}\label{regular}\cite{BBGG}
Every regular subfactor of finite index admits a cyclic unitary
orthonormal basis and a self-adjoint unitary orthonormal basis
containing the identity.
\end{corollary}
\begin{proof}
For a normalizing unitary $v$ the subspace $vL^2(N)$ of
$L^2(M)$ is the automorphism bimodule for $n\mapsto v^*nv$.
It is simple and invertible. By regularity the linear span of
the normalizers is a weakly dense unital $*$-algebra, hence
dense in $L^2(M)$. The orthogonal projection onto any simple
$N$-$N$ summand is therefore nonzero on some $vL^2(N)$ and
induces an isomorphism of simple objects. In particular the
right dimension $d$ is an integer, since each summand has
right dimension one.

The classes of the summands form a finite group. Finiteness
follows from finite length, and products and adjoints of
normalizer representatives realize composition and inversion of
the outer automorphisms. Thus the even part is pointed, meaning
that all its simple objects are invertible. The grading by
their group has neutral component the category of vector spaces.
Theorem~\ref{B} and Corollary~\ref{strength} apply.
\end{proof}

\subsection*{A numerical test from the principal graph}
Let $G$ now denote the matrix of the principal graph, with rows
indexed by the simple $N$-$N$ bimodules and root $0$ corresponding
to the tensor unit. This matrix can differ from the auxiliary
matrix in the proof of Theorem~\ref{B}.

\begin{corollary}\label{global}
Suppose the depth is finite and $d$ is an integer. Determine
$a>0$ by $GG^ta=da$ and $a_0=1$, and put
$\Delta=\sum_i a_i^2$.
Each of the following conditions suffices for both conclusions
of Corollary~\ref{strength}.
\begin{enumerate}
\item $\Delta=p^r q^s$ for primes $p,q$ and nonnegative integers $r,s$.
\item $\Delta<120$.
\item The even part admits a braiding and $\Delta<1800$.
\end{enumerate}
\end{corollary}
\begin{proof}
Frobenius reciprocity identifies $GG^t$ with multiplication
by $X\overline X$ in the convention of Lemma~\ref{integral}.
Its normalized positive eigenvector has entries $\FP(T_i)$.
Thus $\Delta=\FP(\Cat)$. In the first case the category is
solvable by \cite[Theorem~1.6]{ENO}. In the second it is
solvable or group-theoretical by \cite{Dong}, and in the third
it is weakly group-theoretical by the braided result of
\cite{Dong}. Each alternative implies the hypothesis of
Theorem~\ref{B}.
\end{proof}

These bounds concern the global dimension. Even at fixed Jones
index the global dimension can be arbitrarily large.

\subsection*{Compositions of group inclusions}
Let finite groups $H$ and $K$ act outerly on a $\II$ factor $P$.
Identify them with their images in $\op{Out}(P)$, put
$\Gamma=\langle H,K\rangle$, and consider the Bisch--Haagerup
inclusion \cite{BH}
\[
                 N=P^H\ \subset\ P\ \subset\ P\rtimes K=M .
\]

\begin{proposition}\label{BHfamily}
If $\Gamma$ is finite, the even parts are group-theoretical
and have global dimension $|\Gamma|$. The inclusion has index
$|H||K|$ and admits both bases of Corollary~\ref{strength}.
\end{proposition}
\begin{proof}
Write $A={}_NL^2(P)_P$ and $B={}_PL^2(M)_M$, so $X=AB$.
For $g\in\Gamma$ write $U_g$ for the corresponding invertible
$P$-$P$ bimodule, with labels such that $U_gU_l\simeq U_{gl}$.
The two group inclusions give
\[
 \overline A A\simeq\bigoplus_{h\in H}U_h,\qquad
 B\overline B\simeq\bigoplus_{k\in K}U_k .
\]
The second equality is the crossed-product Fourier decomposition.
For the first the map on bounded tensors has components
$|H|^{-1/2}x h(y)$ on $x\otimes_N y$, with right action twisted
by $h$. Averaging over $H$ gives the inner product on the
relative tensor product, and both sides have right dimension
$|H|$. Thus the map is onto.

The pointed category $\mathcal P$ generated by the two sums has
one simple for each element of $\Gamma$. The $N$-$N$ category
of summands of finite sums of $A U_g\overline A$ is precisely
$\Cat$. Indeed it is closed under products by the first
decomposition and contains $X\overline X$. Conversely, expanding
$(X\overline X)^r$ gives the words
$A U_{k_1 h_1 k_2\cdots h_{r-1}k_r}\overline A$.
Allowing identity letters gives every $g\in\Gamma$.

The bimodules $A U_g$ and their summands implement the Morita
equivalence between $\Cat$ and $\mathcal P$. Composing them
with their conjugates gives all $A U_g\overline A$ on one side
and all $U_g$ as summands of $\overline A A U_g$ on the other.
Equivalently, $\Cat$ is the category of bimodules in $\mathcal P$
over the connected algebra $\overline A A$, by the free bimodule
description in Section~\ref{category}. Global dimension is
Morita invariant \cite{ENO}, so $\FP(\Cat)=|\Gamma|$.
Multiplicativity of index gives $[M:N]=|H||K|$.
Theorem~\ref{B} and Corollary~\ref{strength} finish the proof.
\end{proof}

\begin{example}[Unbounded depth at index six]\label{six}
For each prime $p\ge5$ take $\Gamma=\op{PSL}_2(\mathbb F_p)$
and let $H,K$ be generated by the images of $S,ST$, respectively,
where
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The relations $S^2=(ST)^3=-I$ give orders two and three in
the quotient. The two generators recover $T$, whose powers
and their conjugates by $S$ give the upper and lower elementary
matrices. These generate by row reduction.
An outer action is obtained by permuting the tensor factors
of $\overline{\bigotimes}_{\Gamma\times\mathbb N}\mat2$
by left translation in the first coordinate. A nonidentity
translation moves a trace-zero unitary supported at $(1,n)$
to an orthogonal one for every $n$. These unitaries form a
central sequence, so the translation cannot be inner.

By reciprocity,
\[
 \dim\End_{N-M}(AB)
 =\dim\Hom_{P-P}(\overline A A,B\overline B)
 =|H\cap K|=1 .
\]
Thus these irreducible inclusions all have index six, while
$\Delta=p(p^2-1)/2$. A bound $2r$ on their depths would put
every even simple in $(X\overline X)^r$, since the unit occurs
in $X\overline X$. Hence $\sum_i a_i\le6^r$ and
$\Delta\le6^{2r}$, a contradiction.
\end{example}

\subsection*{Beyond group-theoretical even parts}
The distinction between group-theoretical and weakly
group-theoretical occurs already for inclusions with
two-dimensional first relative commutant.

\begin{example}\label{ty}
Let $p\equiv3\pmod4$ be prime, $A=\mathbb F_p^2$, and
$\chi(x,y)=\zeta_p^{x_1y_1+x_2y_2}$. Consider the
Tambara--Yamagami category $\mathcal T=\op{TY}(A,\chi,1/p)$
of \cite{TY}. Its simples are the invertible objects $a\in A$
and one self-dual object $m$, with
\[
             am=ma=m,\qquad m^2=\bigoplus_{a\in A}a .
\]
Thus $\FP(m)=p$. The standard associators are unitary, since
their matrices are monomial with entries of modulus one on
the support, or the normalized character matrix of $\chi$.
The grading with $m$ odd has pointed neutral component, so
$\mathcal T$ is nilpotent. On the other hand $\chi$ has no
Lagrangian subgroup. Indeed $\chi(x,x)=1$ forces $x=0$ since
$-1$ is a nonsquare modulo $p$. The criterion of \cite{GNN}
therefore excludes group-theoreticity.

Realize $\mathcal T$ fully faithfully by bifinite $P$-$P$
bimodules over a $\II$ factor as in \cite{Y}. Set
$V=\id\oplus m$ and take
\[
                  N=P\ \subset\ M=\End_{-P}(V)
\]
via the left action. The right dimension of $V$ is $1+p$ by
the fusion rules. Thus $M$ is a matrix amplification of $P$,
and $ {}_NL^2(M)_N\simeq V\overline V$ by the identification
of matrices with columns tensored over $P$ with rows.
Consequently
\[
 [M:N]=(1+p)^2,\qquad N'\cap M=\End_{P-P}(V)\simeq\C^2 .
\]
As $V\overline V$ contains every simple, the even part is exactly
$\mathcal T$. This gives both bases at index $16$ for $p=3$,
and at unbounded indices as $p$ varies.

These inclusions lie outside Theorem~\ref{A}. Indeed the column
bimodule $ {}_MV_P$ implements the Morita equivalence between
$M=\End_{-P}(V)$ and $P$. Tensoring on the right by this column
takes $X$ to $V$ and $X\overline X X$ to $V\overline V V$.
The latter contains $m^2$ as a summand, hence contains every
nonidentity invertible simple of $\mathcal T$, whereas $V=1\oplus m$
contains none of them. The depth-two condition therefore fails.
\end{example}

\section{Index five}\label{five}

For the finite-depth case we only need to know the even parts
of the standard invariants on the classification list. We give
the calculation in a crossed-product model. Recall that a fusion
category is group-theoretical if it is Morita equivalent to a
pointed fusion category, one in which every simple is invertible.
A pointed fusion category is graded by its group of simples, with
neutral component the category of vector spaces. Thus every
group-theoretical category is weakly group-theoretical.

\begin{lemma}\label{sub}
The even parts of a finite group--subgroup subfactor and its dual
are group-theoretical.
\end{lemma}
\begin{proof}
Let $N=P\rtimes H\subset P\rtimes G=M$ for an outer action of a
finite group $G$, and denote the implementing unitaries by $u_g$.
A unitary representation $\pi$ of $G$ gives the $M$-$M$ bimodule
$V_\pi\otimes L^2(M)$ with the usual right action. On the left,
$P$ acts on the second factor and $u_g$ acts by
$\pi(g)\otimes u_g$. This defines a fully faithful tensor functor.
Indeed $P'\cap M=\C$ forces a bimodule intertwiner to be a scalar
matrix on the multiplicity spaces, and commutation with the $u_g$
makes it an intertwiner of representations. For tensor products
the identification on elementary tensors is
\[
 (v\otimes x u_g)\otimes_M(w\otimes y)
       \longmapsto v\otimes\sigma(g)w\otimes x u_g y
 \quad(x\in P,\ y\in M),
\]
where $w\in V_\sigma$.
To check the formula, identify $L^2(M)\otimes_M
(V_\sigma\otimes L^2(M))$ with $V_\sigma\otimes L^2(M)$
by the left action on the second module. This gives the displayed
map and shows it is unitary. It intertwines the left action
because $u_h$ acts on the multiplicity space by
$\pi(h)\otimes\sigma(h)$. Associativity follows from the
representation law.

Under this functor $\overline X X=L^2(M)\otimes_N L^2(M)$
corresponds to the permutation representation on $G/H$.
On a dense subspace the identification is
\[
     x u_g\otimes_N y\ \longmapsto\ \delta_{gH}\otimes x u_g y
       \qquad(x\in P,\ y\in M).
\]
It respects balancing since multiplying $x u_g$ on the right
by elements of $P u_h$, $h\in H$, preserves the coset $gH$.
For two elementary tensors their scalar inner product is
\[
       \tau\big(y^* E_N(u_g^* x^*x' u_{g'}) y'\big).
\]
The expectation vanishes if $gH\ne g'H$ and fixes its argument
otherwise. This proves isometry. For a fixed $g$ the vectors
$u_g y$ are dense in $L^2(M)$ as $y$ ranges over $M$, proving
surjectivity on every coset summand. Left multiplication by
$u_h$ translates $gH$ to $hgH$, as required.

Let $K=\bigcap_{g\in G}gHg^{-1}$ be the kernel of the permutation
action. The induced representation of $G/K$ is faithful, so its
matrix coefficients separate points. Products of coefficients
are coefficients of tensor products and complex conjugation
corresponds to duals. The generated unital self-adjoint algebra
therefore consists of all functions on the finite group $G/K$.
By Schur orthogonality every irreducible representation of $G/K$
must occur in these tensor products. Consequently the $M$-$M$
even part is $\op{Rep}(G/K)$.

The category $\op{Rep}(G/K)$ is Morita equivalent to the
category of $G/K$-graded vector spaces. Indeed, let the graded
category act on vector spaces by forgetting degrees. A module
endofunctor is tensoring by a vector space, and its structure
maps for the one-dimensional homogeneous objects give a group
representation on that space, up to the convention of opposite
multiplication. This identifies the dual category.
The other even part is Morita equivalent to the first, and
passing to the dual subfactor interchanges them.
\end{proof}

\begin{proof}[Proof of the finite-depth assertion of Theorem~\ref{C}]
Let $N\subset M$ have finite depth and index five.
Since five is square-free, Corollary~\ref{sqfree} gives
$N'\cap M=\C\id$. We may therefore apply the classification of
Izumi, Morrison, Penneys, Peters and Snyder
\cite[Theorem~1.1]{IMPPS}. The finite-depth list consists of
the five group--subgroup standard invariants associated with
\[
 \{1\}\subset C_5,\quad C_2\subset D_{10},\quad
 C_4\subset C_5\rtimes C_4,\quad A_4\subset A_5,\quad S_4\subset S_5,
\]
and the duals of the last two. Here $D_{10}$ has order ten and
$C_4$ acts on $C_5$ through its full automorphism group.
The classification concerns standard invariants. To pass to
the given inclusion, recall that the endomorphism algebras of
alternating tensor powers of $X$ and $\overline X$ are the
higher relative commutants. Their projections give the simple
summands, and the tensor operations and intertwiners are part
of the standard invariant. Thus the two even parts agree up to
tensor equivalence with those of the corresponding model.
Lemma~\ref{sub} and Theorem~\ref{B} apply to the given
inclusion. No isomorphism of the ambient factors with the model
factors is needed.
\end{proof}

In particular Corollary~\ref{strength} gives a self-adjoint
basis containing the identity in all seven finite-depth cases.
The five permutation actions above are faithful, so the
calculation in Lemma~\ref{sub} gives global dimensions
$5,10,20,60,120$, respectively. The last value lies exactly
at the endpoint excluded by the second test in
Corollary~\ref{global}.

For the remaining assertion of Theorem~\ref{C} we pass to the
commuting squares of Bisch and C\'aceres. The first square already
contains the required five projections.

\begin{proposition}\label{star}
Let the initial square be a nondegenerate commuting square
of \cite[\S5]{BC} for the four-star $S(2,2,2,2)$, with abelian
initial algebra on the central vertex and the four endpoints.
The horizontal limit inclusion admits a cyclic unitary orthonormal
basis with generator in $A_{1,1}$, the upper right algebra of the
square. It also admits a basis of self-adjoint unitaries containing
$1$, all in $A_{1,1}$. This applies in particular to the
irreducible hyperfinite $A_\infty$ examples of index five in this family.
\end{proposition}
\begin{proof}
Use the convention of \cite[(5.1)]{BC} and write the square as
\[
 \begin{matrix}
   A_{1,0}&\subset&A_{1,1}\\
   \cup&&\cup\\
   A_{0,0}&\subset&A_{0,1}.
 \end{matrix}
\]
The horizontal limits are $N=A_{0,\infty}$ and $M=A_{1,\infty}$.
The initial algebra $A_{0,0}$ is $\C^5$. There are four intermediate
vertices, each adjacent to the centre and its own endpoint.
Each intermediate vertex therefore receives two paths from
the initial vertices. At the next step the centre receives
two paths through each of four neighbours, while each endpoint
receives two through its unique neighbour. Thus
\[
 A_{0,1}\simeq\mat2^{\oplus4},\qquad
 A_{1,1}\simeq\mat8\oplus\mat2^{\oplus4}.
\]
Each copy of $\mat2$ embeds once into the central $\mat8$ and
once into its own endpoint summand. Consequently, up to unitary
conjugacy, $A_{0,1}\subset A_{1,1}$ is the tensor product of
the identity on $\mat2$ with
\[
 \C^4\longrightarrow\mat4\oplus\C^4,\qquad
 y\longmapsto(\operatorname{diag}(y),y).
\]
To compute the trace let $a,b,c$ be the Perron--Frobenius weights
at the centre, an intermediate vertex and an endpoint.
If $\delta$ is the graph norm, the three equations are
$\delta a=4b$, $\delta b=a+c$ and $\delta c=b$. Hence
$a=4c$ and $\delta^2=5$. The Markov trace on the last
algebra gives a central-block minimal projection four times
the weight of an endpoint projection. The $j$th coordinate
projection of $\C^4$ maps to $(e_{jj},e_j)$, where $e_j$
is the corresponding coordinate projection at the endpoints.
Pairing against it, the numerator has weights $4$ and $1$
and the denominator has weight $5$. Thus
\begin{equation}\label{star-expect}
             E(X,y)_j=\frac{4X_{jj}+y_j}{5}.
\end{equation}

Let $f_l=\frac12(\mathrm i^{kl})_{k=0}^3$ for $0\leq l\leq3$.
These are the four columns of the normalized Fourier matrix.
The five projections
\[
       p_0=(0,1_{\C^4}),\qquad
       p_{l+1}=(f_l f_l^*,0)\quad(0\leq l\leq3)
\]
partition unity. Since all entries of $f_l$ have modulus $1/2$,
\eqref{star-expect} gives $E(p_j)=\frac15\id$ for every $j$.

Restore the matrix factor by putting $P_j=1_2\otimes p_j$.
For $x\in A_{1,1}$ and $k\ge1$, we have $x\in A_{1,k}$.
The commuting square between columns $k$ and $k+1$ gives
$E_{A_{0,k+1}}(x)=E_{A_{0,k}}(x)$. By induction these
expectations all equal $E_{A_{0,1}}(x)$. The orthogonal
projections onto $L^2(A_{0,k})$ increase strongly to the
projection onto $L^2(N)$. It follows that
$E_N(P_j)=E_{A_{0,1}}(P_j)=\frac15\id$ for every $j$.
In particular
\[
              u=\sum_{j=0}^4 \zeta_5^j P_j
\]
has order five and satisfies \eqref{moments}. The index is five
by the squared graph norm, so Lemma~\ref{cyclic} applies.
The factor $\mat2\otimes 1$ in $A_{0,1}$ commutes with every
$P_j$. For its matrix units $f_{ab}$, Lemma~\ref{sym} gives
the second basis explicitly as
\[
  1,\qquad f_{12}u^k+f_{21}u^{-k}\quad (1\le k\le4).
\]
All five elements belong to $A_{1,1}$.
The existence of irreducible hyperfinite $A_\infty$ realizations
in this family follows from \cite[Table~5 and Theorem~5.4]{BC}.
\end{proof}

\section*{Acknowledgements.}
Bakshi  gratefully acknowledges support from the Anusandhan
National Research Foundation (ANRF), Government of India, through the
Prime Minister Early Career Research Grant
\mbox{ANRF/ECRG/2024/002328/PMS}.

\section*{Use of artificial intelligence}
I made extensive use of artificial intelligence in preparing this
paper. Conversations with OpenAI's ChatGPT  (GPT-6.3 Astra Medium) played a substantial
role in developing the mathematical constructions and proofs,
exploring examples, searching the literature, and drafting and
revising the \LaTeX{} manuscript. I also obtained a review report
from Anthropic's Claude (Opus 5.6 High). I take responsibility for the mathematical
claims, references and exposition. I thank OpenAI
for access through its \emph{ChatGPT for Academic Researchers}
program and Anthropic for access through its \emph{Claude Team
plan for scientists}.

\end{document}